\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in,top=1.02in,bottom=0.97in,headheight=15pt,headsep=19pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,fancyhdr}
\usepackage[expansion=true]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Balanced sums of products of four almost primes},
  pdfauthor={Jacob H. Johnson},
  pdfsubject={Additive number theory},
  pdfkeywords={almost primes, linear sieve, dispersion method, Kloosterman sums}
}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}
  \begingroup
  \centering\setlength{\parskip}{0pt}%
  {\LARGE\bfseries\parbox{.52\linewidth}{\centering\@title}\par}
  \vspace{12pt}
  {\large\scshape\@author\par}
  \vspace{5pt}
  {\small\@date\par}
  \endgroup
  \vspace{11pt}}
\renewcommand{\section}{\@startsection{section}{1}{0pt}%
  {-3.4ex plus -.8ex minus -.2ex}{1.2ex plus .3ex}%
  {\normalfont\large\bfseries}}
\makeatother
\renewenvironment{abstract}{\par\small
  \advance\leftskip by 1.5em\advance\rightskip by 1.5em
  \noindent\textsc{Abstract.}\enspace}{\par\medskip}
\newcommand{\lead}[1]{\par\noindent\textbf{#1}\enspace\ignorespaces}

\newcommand{\eps}{\varepsilon}
\newcommand{\Z}{\mathbb Z}

\newcommand{\one}{\mathbf 1}
\newcommand{\M}{\mathcal M}

\newcommand{\vp}{\varphi}

\newcommand{\e}{\mathrm e}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern1pt #1}}
\title{Balanced sums of products of four almost primes}
\author{Jacob H. Johnson}
\date{December 2026}
\begin{document}
\newcommand{\ee}[1]{\mathrm{e}(#1)}
\newcommand{\G}{\mathcal G}
\newcommand{\B}{\mathcal B}
\newcommand{\Sig}{\mathfrak S}
\newcommand{\PP}{\mathcal P}
\newcommand{\wt}{\widehat}
\pdfbookmark[1]{Introduction and main result}{overview}
\maketitle
\begin{abstract}
We give a proposed proof that for every sufficiently large integer $X$ there are $\gg X/(\log X)^4$ ordered representations $uc+ve=X$ with $\sqrt X/2<u,c,v,e<\sqrt X$. Each variable has at most three prime factors counted with multiplicity, and $ucve$ is squarefree and coprime to $X$. We take $c$ prime. For even $X$ we take $u$ to be a product of two odd primes, and for odd $X$ we take it to be twice such a product. A short prime factor of $u$ permits a dispersion estimate in which the residue grows with the target. We retain the reciprocal phase and apply the spectral estimate of Assing, Blomer and Li. Switching the sieved variable then gives a positive difference of two linear sieve bounds. Two integer enumerations certify the numerical margin.
\end{abstract}

\begin{center}
\large\bfseries Introduction
\end{center}
\noindent How few prime factors can one allow in each entry of a balanced solution of $uc+ve=X$? Balance rules out taking a factor equal to one. Squarefreeness forces pairwise coprimality.

Write $P_j$ for a positive integer with at most $j$ prime factors counted with multiplicity. Write $\Omega$ for this count. For an integer $X$ set
\[
 T=\sqrt X,\qquad L=\log X,\qquad
 t=\begin{cases}1&2\mid X,\\2&2\nmid X,\end{cases}
 \qquad \mathfrak S(X)=\prod_{r\mid X,\ r>2}\frac{r-1}{r-2},
\]
where $r$ in a prime product is prime.

\medskip\lead{Main theorem (proposed).} For every sufficiently large integer $X$ there are
more than $0.015 K_*D_X^*$ ordered solutions of
\[
 uc+ve=X,\qquad T/2<u,c,v,e<T,\qquad
          \max_{a\in\{u,c,v,e\}}\Omega(a)\le3.
\]
The product $ucve$ is squarefree and coprime to $X$. Its odd prime divisors exceed $X^{1/42}$. We can require
\[
 u=tpq,\qquad c=\ell,\qquad p,q,\ell\text{ distinct odd primes},\qquad
 \Omega(v)\in\{2,3\},\qquad v,e\text{ odd}.
\]

Here $D_X^*=\mathfrak S(X)X/L^4$ and $K_*$ is the positive absolute constant of Section 10. Thus the pattern in the order $(u,c,v,e)$ is $(P_2,\mathrm{prime},P_3,P_3)$ for even targets. For odd targets the factor 2 accounts for the third prime of $u$.

\medskip
{\small\noindent\textit{2020 Mathematics Subject Classification.} Primary 11N36. Secondary 11P32, 11P55.\par}
\newpage
\lead{Previous work.} The motivating paper \cite[Corollaries 1.3 and 1.4]{H} treats $X=2^k$ and obtains the same order of magnitude with eleven prime factors per variable, or nine under Ramanujan at 2. Its determinant sieve also allows variable coefficients and scales. Here we fix both coefficients to one, retain the balanced window and seek a smaller factor count for arbitrary targets. The threshold is ineffective because the proof uses Siegel--Walfisz.

Writing the equation as a determinant with rows $(u,v)$ and $(-e,c)$ relates it to the twisted determinant estimates of Grimmelt and Merikoski \cite[Theorem 10.1 and Remark 4]{GM} and to the prime-entry counts of Guria \cite[Theorems 1.2 and 1.3]{G}. In the present problem the determinant is as large as the square of the side length. Our approach starts by prescribing two short intervals for $u$ and $c$ and switching the roles of the divisors of $X-uc$.

\lead{Method.} The smaller prime of $u/t$ supplies a short variable for dispersion. For each pattern of prime sizes in the other summand we divide the modulus among three factors. The division determines the available sieve level. Sections 1--10 deduce the theorem from the distribution estimate (1), proved in Sections 11--16. Sections 17--18 give a signed minor-arc corollary for these particular polynomials.

\section{A fixed target and a small prime}
Throughout the proof $X$ is the given target. All decimal exponents are exact rationals. Put
\[
 a=0.028,\qquad b=0.026,\qquad h_0=0.02405,\qquad h_1=0.02410.
\]
An integer is $z$-rough if it has no prime divisor strictly smaller than $z$.

Partition $(X^{h_0},X^{h_1}]$ into intervals $(P,P']$ with ratio $1+10^{-6}$, shortening the last interval if necessary. For each interval take primes
\[
 P<p\le P',\qquad
 \frac{0.7071T}{tP}<q\le\frac{0.707105T}{tP},\qquad
 0.7071T<\ell\le0.70711T .
\]
Require $(tpq\ell,X)=1$. Let $\mathcal T$ be this family of triples, $H=|\mathcal T|$, and put $u=tpq$, $c=\ell$, $A=uc$. Thus
\[
 0.7071<u/T<0.70711,\qquad 0.7071<c/T\le0.70711
\]
since $0.707105(1+10^{-6})<0.70711$. The three prime ranges are disjoint for large $X$ because their exponents are near $0.024$, $0.476$ and $0.5$. Hence $A$ determines the triple and its interval.

\lead{Size.} We have $H\asymp X/L^2$. Indeed for a given $p$ the other two intervals give $\asymp X/(pL^2)$ choices by the prime number theorem, uniformly in $P$. Only $O(1)$ primes above $X^{h_0}$ divide $X$. Mertens' theorem gives
\[
 \sum_{X^{h_0}<p\le X^{h_1},\ p\nmid X}\frac1p\longrightarrow
 \log(h_1/h_0)>0.
\]
In particular the range for $p$ is a fixed interval of exponents, so it costs no additional power of $L$.

\lead{Two windows.} Set $I=(0.70,0.714]$ and $J=(0.70,0.7144]$. For any $v/T\in I$ and $ve=X-A$, the other variable satisfies $e/T\in J$, since
\[
 0.70<\frac{1-0.70711^2}{0.714}\le \frac eT
 \le\frac{1-0.7071^2}{0.70}<0.7144 .
\]
The integer $X-A$ is odd and coprime to $X$, so all its positive divisors are odd units modulo $X$. This handles parity before either sieve is used.

\section{Switching the variable that is sieved}
For each triple let $m$ be a divisor of $X-A$ and put $n=(X-A)/m$. Define two counts.
\begin{itemize}
\item In $G$ take $m=v$ with $m/T\in I$, $m$ $X^a$-rough and $\Omega(m)=2$ or $3$. Require $n=e$ to be $X^b$-rough.
\item In $B$ take $m=e$ with $m/T\in J$, $m$ $X^b$-rough and $4\le\Omega(m)\le19$. Require $n=v$ to be $X^a$-rough. No window on $n$ is necessary here.
\end{itemize}
Each failure of $\Omega(e)\le3$ in $G$ occurs in $B$, since $20b>1/2$. The first product already has the required factor counts. Thus $G-B$ is a lower bound before removing squares. This switch allows the indicator of an exact range of $\Omega$ to stay on the modulus side in both estimates.

\lead{Ordered labels.} Let $\widetilde G,\widetilde B$ be the same counts with each modulus $m$ weighted by the number of distinct ordered lists of primes with product $m$ divided by $j!$, where $j=\Omega(m)$. The weight belongs to $[0,1]$ and equals one for squarefree $m$. Writing $R_X$ for the number of desired solutions and $Z=\lfloor X^{1/42}\rfloor$, we have the conservative bound
\[
 R_X\ \ge\ \widetilde G-\widetilde B-2^{82}X/Z .
\]
Indeed, on a squarefree tuple in $G$ failing the factor test for $e$, the upper count subtracts weight one. Tuples with a repeated prime are charged separately. The two summands are coprime since the first is a unit modulo $X$. The first is squarefree. A repeated prime in the second must exceed $X^{1/42}$. For each possible repeated prime $r>Z$ on either side, there are at most $2\lfloor X/r^2\rfloor$ choices of the affected summand and its side. Each of the four entries has at most 20 prime factors after removing the possible single factor 2, by the strict upper window and prime cutoff. There are thus at most $2^{81}$ ways to split the two summands, by assigning occurrences of each prime to one of the two factors. Sum using $\sum_{n>Z} n^{-2}\le1/Z$.

\lead{Plan for both counts.} Split the labelled factorizations into finitely many cells in their logarithmic coordinates. Each cell specifies a factorization $m=m_1m_2$ using whole labels, and a level $X^D$. A linear sieve on $n$ produces divisibility tests
\[
 d\mid n\qquad\Longleftrightarrow\qquad A\equiv X\pmod{md}
 \quad\text{on the family }m\mid X-A.
\]
Our task is to estimate the signed remainder summed over both $m$ and $d$. Estimating an absolute error separately for each $m$ would lose the essential cancellation.

\section{Distribution and linear sieve inputs}
\lead{Distribution lemma.} Put $\theta=7/32$ and write $n\sim U$ for $U<n\le 2U$. Let $U=X^h$ with $h_0\le h\le h_1$ and $UV\asymp X$. Take $\alpha$ to be the indicator of primes in a subinterval of $(U,2U]$ excluding divisors of $X$, and $|\beta_{m'}|\le 1$. Define
\[
 \Delta(k)=\sum_{n\sim U,\,m'\sim V}\alpha_n\beta_{m'}
 \left(\one_{nm'\equiv X\bmod k}-\frac{\one_{(nm',k)=1}}{\vp(k)}\right).
\]
For $i=1,2,3$, suppose $|\gamma_i|\le 1$ is supported on integers $k_i\sim Q_i$ coprime to $X$. Allow $Q_1=1/2$ for the singleton $k_1=1$. Require each supported $k_2,k_3$ to have a prime divisor at least $X^{0.026}$ and $Q_1 Q_2 Q_3\le X^{0.598}$. Then for any fixed $R>0$ we claim
\begin{equation}
 \left|\sum_{k_1,k_2,k_3}\gamma_1(k_1)\gamma_2(k_2)\gamma_3(k_3)
          \Delta(k_1k_2k_3)\right|\ll_{R,\eps} X L^{-R}
\end{equation}
uniformly when, for some fixed sufficiently small $\eps>0$,
\begin{equation}
 Q_1< U X^{-\eps},\qquad U^2Q_2Q_3^2<X^{1-8\eps},\qquad
 X^\theta UQ_1Q_2^5Q_3^2<X^{2-15\eps}.
\end{equation}
The three-factor arrangement and the first three size conditions of Lichtman \cite[Proposition 5.2, p.~20]{L} motivate (1)--(2). That proposition has more general short coefficients and a fourth size condition. We prove the required special case for these prime intervals and modulus supports directly. We retain the small phase from additive reciprocity throughout separation. Our spectral input is \cite[Theorem 2.3]{ABL}.

\lead{Linear sieve.} Use the Rosser--Iwaniec linear sieve in Wu \cite[pp.~219--220, Lemma 2.2]{W}. For a finite sequence with nonnegative multiplicities, assume divisibility counts $M g(d)+r_d$ for squarefree $d$ supported on the sieving primes. Here $M>1$, $g$ is multiplicative, $0\le g(r)<1$ and $V(z)=\prod_{r<z}(1-g(r))$ satisfies the one-sided dimension-one bound of \cite[(2.3)]{W}, namely $V(z_1)/V(z_2)\le(\log z_2/\log z_1)(1+K/\log z_1)$ for an absolute $K$ and $2\le z_1\le z_2$. For $2\le z\le Q^{1/2}$ the lower and upper bounds have respective main terms
\[
 M V(z)\big(f(s)+O(\eta)+o(1)\big),\qquad
 M V(z)\big(F(s)+O(\eta)+o(1)\big),\qquad s=\log Q/\log z.
\]
For fixed $0<\eta<1/8$ the error inside each parenthesis is
$\ll\eta+\eta^{-8}\exp(K)(\log Q)^{-1/3}$ by \cite[(2.4)--(2.5)]{W}. In the range $2\le s\le4$ used here, integration of \cite[(2.6)]{W} gives
\[
 sf(s)=2\e^\gamma\log(s-1),\quad
 sF(s)=2\e^\gamma\left(1+\int_3^{\max(3,s)}\frac{\log(v-2)}{v-1}\,dv\right).
\]
Each remainder is a signed sum of $O_\eta(1)$ expressions $\sum_{d\mid P(z)}\lambda(d)r_d$ with $P(z)$ the sieving prime product. For every $Q=Q'Q''$ with $Q',Q''\ge1$, each weight is a convolution of two functions bounded by one, supported up to $Q'$ and $Q''$. Label multiplicities can be made integral by multiplying through by $j!$.

\section{Choosing an admissible modulus}
Put $A_0=0.024$. Let a cell specify a nonempty proper group of labels with product $m_1$ and complementary product $m_2$. Suppose the exponent of $m_1$ lies in $[l_0,l_1]$ up to $o(1)$, and $m_1m_2\asymp T$. Use a level $Q=X^D$ with
$0.05\le D\le0.0975$. Factor $d=d_1d_2$ by the well-factorability assertion of Section 3, so $d_1\le X^{A_0}$ and $d_2\le X^{D-A_0}$.

For $\lambda_0\in[l_0,l_1]$ the two ways of forming the modulus in (1) are
\begin{center}
\begin{tabular}{@{}clllc@{}}
\toprule
Choice & $k_1$ & $k_2$ & $k_3$ & Upper exponent $B_0$ of $k_2$\\
\midrule
I & $d_1$ & $m_1d_2$ & $m_2$ & $\lambda_0+D-A_0$\\
II & $d_1$ & $m_1$ & $m_2d_2$ & $\lambda_0$\\
\bottomrule
\end{tabular}
\end{center}
Here $\lambda_0$ is the exponent of $m_1$ up to $o(1)$. The complementary upper exponent for $k_3$ is $C_0=1/2+D-A_0-B_0$. The scales of the factors can be smaller. Each left side in (2) is increasing in every modulus scale occurring in it.

It suffices to have
\begin{equation}
 2D+0.0004\le B_0,\qquad 3B_0+2D\le0.7808.
\end{equation}
Indeed, for $U=X^{h+o(1)}$ with $h_0\le h\le h_1$, the first inequality in (2) has slack $h-A_0\ge0.00005$ before $\eps$. The next two left-side exponents are at most
\[
 \begin{aligned}
 2h+B_0+2C_0&=1+2(h-A_0)+2D-B_0\le0.9998,\\
 7/32+h+A_0+5B_0+2C_0
 &=1+7/32+(h-A_0)+3B_0+2D\le1.99965.
 \end{aligned}
\]
We may take $\eps\le10^{-6}$ sufficiently small and absorb dyadic constants and $o(1)$ perturbations. The product bound follows from $1/2+D\le 0.5975$. Each of the last two factors contains a prime label at least $X^{0.026}$. For each nonempty dyadic block one may use the same represented split to bound both scales, up to factors of two.

Substituting in (3) gives the two admissible upper limits on $D$,
\begin{equation}
 D_{\rm I}=\min\left(l_0-0.0244,\frac{0.8528-3l_1}{5}\right),\quad
 D_{\rm II}=\min\left(\frac{l_0-0.0004}{2},\frac{0.7808-3l_1}{2}\right).
\end{equation}

\section{The sequence and its distribution remainder}
Fix a cell, its choice of labels, and one of the assignments in Section 4. The cell will restrict separate blocks of primes to fixed exponent intervals. In addition, $m=m_1m_2$ must be in $TI$ or $TJ$, and $(m,2X)=1$.

\lead{Separation of the window.} Split $m_1$ into intervals $(s,s']$ with ratio at most $1+L^{-3}$. For a window $(c_1T,c_2T]$ put
\[
  c_1T/s <m_2\le c_2T/s'\quad\text{in the lower count},\qquad
  c_1T/s'<m_2\le c_2T/s\quad\text{in the upper count}.
\]
This gives an inner family for $G$ and an outer family for $B$. These rectangles are disjoint in $m_1$, and only $O(L^4)$ are needed. In the main term the error from the window edges is negligible by Section 7. No estimate in short intervals for the actual remainders is needed.

For each fixed $j$ and cell, apply the sieve once to the union of the rectangles. In particular the sieve weights can be kept fixed when we later sum over rectangles. Take all values $n=(X-A)/m$ from the labelled choices and triples with $m\mid X-A$, keeping multiplicities. Let $w_m$ be the chosen label count divided by $j!$. It is at most one. Set
\[
 M=H\sum_m\frac{w_m}{\vp(m)} ,\qquad
 \mathcal P=\{r\text{ prime}:r\nmid2X\},\qquad
 g(d)=1/\vp(d)\quad(d\mid P(z)).
\]
Here $P(z)=\prod_{r<z,\ r\in\mathcal P}r$. Write $r_d$ for the difference between the weighted count with $md\mid X-A$ and $Mg(d)$. To match Wu's notation exactly, multiply the sequence by $j!$ to obtain integer multiplicities. Take the reference size $j!(M+2)$ and the local weight $w(r)=r/(r-1)$ for primes in $\mathcal P$, zero otherwise. Wu's remainder is $j!(r_d-2g(d))$. After dividing by $j!$, the shift changes the main term by $O_\eta(1)$ and costs $O_\eta(\sum_{d\le Q}1/\vp(d))\ll_\eta L^2$ in the remainder. The cutoffs in Section 7 satisfy $z\le Q^{1/2}$, including equality on part of the upper grid.

For either sign and any of the individual sieve weights,
\begin{equation}
 \left|\sum_{d\mid P(z)}\lambda(d)r_d\right|\ll_R X L^{-R}
\end{equation}
for every fixed $R$. We prove this estimate next.

\lead{The short convolution variable.} In (1) use the prime $p$ for the variable at scale $U$ and $tq\ell$ for that at scale $V$, with the restrictions of Section 1. Split into dyadic ranges as needed. The coefficients of $tq\ell$ are bounded by one by unique factorization. Use $U=P$ for each short prime bin. Its endpoint is allowed by Section 3 and the long variable has size comparable to $X/U$. There are $O(L)$ bins. The coefficients in each bin are independent of the exact prime chosen there.

\section{Proof of the signed estimate}
First use the comparator $\one_{(A,md)=1}/\vp(md)$ for each triple in place of $1/(\vp(m)\vp(d))$. The replacement costs a power saving. Indeed
\[
 \frac{\vp(m)\vp(d)}{\vp(md)}
  =\prod_{r\mid(m,d)}(1-1/r)=1+O(X^{-b})
\]
because $m$ is $X^b$-rough with boundedly many factors. For fixed $md$ the number of triples lost by the unit restriction is $O(X^{1-h_0})$. Each such product $A\le X$ is a multiple of a prime $\ge X^{h_0}$ dividing $md$, of which there are $O(1)$, and $A$ determines the triple. There is no loss from 2 since $md$ is odd. Sum these errors using $\sum_{m,d}1/\vp(md)\ll L^3$ in the ranges at hand.

\lead{Separating the divisor weights.} Use $\lambda(d)=\sum_{d_1d_2=d}\lambda_1(d_1)\lambda_2(d_2)$ as in Section 4. Restrict both factors to divisors of $P(z)$ and impose $(d_1,d_2)=1$ by $\sum_{k\mid(d_1,d_2)}\mu(k)$. For $k\le L^K$ the two divisibilities are separate restrictions. The tail is harmless. Indeed for any $m,d_1,d_2$ the congruence and its comparator together cost
\[
 \ll XL/(m d_1 d_2)+1
\]
by uniqueness of $A$ and the elementary bound on the reciprocal totient. The harmonic part with $k>L^K$ costs
$\ll X L^4\sum_{k>L^K}k^{-2}$. The unit part costs
$\ll X^{1/2+D}\sum_k k^{-2}$. Here one may sum over the whole labelled family and all triples at once. Take $K>R+6$.

For each remaining $k$, the three coefficients in (1) are independent. Each group of labels defining $m_1$ or $m_2$ has bounded multiplicity by unique factorization. When a group is multiplied by $d_2$, a given product has only $O(1)$ possible extractions of the prescribed prime labels, since those primes exceed or equal $X^b$ and the product is at most $X$. This remains true when a prime divides both a label and $d_2$. The coefficients are therefore bounded by constants, and can be rescaled in (1). The condition of being coprime to $X$ holds separately on all three factors.

The prime bins, rectangles and dyadic choices cost only a fixed power of $L$, as does the short sum over $k$. The cells themselves are finite in number independently of $X$. Apply (1) with a sufficiently large logarithmic saving, using Section 4. This proves (5). Its sign is unrestricted. In particular it controls the lower-sieve error for an individual target.

\section{Normalization and the prime integrals}
For a sieve cutoff $z=X^\xi$ in our fixed ranges, Mertens' formula gives
\[
 V(z)=\prod_{\substack{r<z\\r\nmid2X}}\left(1-\frac1{r-1}\right)
 =(1+o(1))\frac{\e^{-\gamma} C\Sig(X)}{\xi L},
 \qquad C=2\prod_{r>2}\left(1-\frac1{(r-1)^2}\right).
\]
This is uniform in the target since only $O(1)$ primes $\ge z$ divide $X$. The one-sided dimension condition in Section 3 follows from Mertens with relative error $O(1/\log z_1)$ for products on $[z_1,z_2)$, since deleting primes only reduces the inverse product.

Use the common scale $\M=H C\Sig(X)/L^2$. With a fixed exponent cell $E$ and a window $(c_1,c_2]$, the labelled harmonic sum has limit
\begin{equation}
 L\sum_m\frac{w_m}{\vp(m)}\ \longrightarrow\ 
 \log(c_2/c_1)\int_{\substack{t_1+\cdots+t_j=1/2\\(t_1,\ldots,t_j)\in E}}
 \frac{dt_1\cdots dt_{j-1}}{j!\,t_1\cdots t_j}.
\end{equation}
The $t_i$ are the exponents $\log r_i/L$. All are at least $a$ on the good side and $b$ on the bad side. The cell may constrain the sum of several coordinates.

\lead{Proof of (6).} Replace $1/\vp(m)$ by $(1+O(X^{-b}))/m$. The deleted prime factors of $X$ have total effect $O(L X^{-b})$ after normalization, by harmonic summation over the other primes. For fixed first $j-1$ primes with product $P_0$, the last prime lies in $(c_1 T/P_0,c_2 T/P_0]$. Its reciprocal sum multiplied by $L$ tends uniformly to $\log(c_2/c_1)/(1/2-\sum_{i<j}t_i)$ away from the cell boundaries, on the contributing region. This follows from the prime number theorem since the scale is at least a constant times $X^b$. The normalized last sum is bounded throughout by the same theorem. The measures $\sum_{r\text{ prime}}r^{-1}\delta_{\log r/L}$ converge weakly on compact positive intervals to $dt/t$ by Mertens. Boundaries of our cells have measure zero in the displayed simplex, so deleting their shrinking neighborhoods introduces $o(1)$ error. This proves (6). The inner and outer rectangles of Section 5 give the same limit by squeezing between fixed windows with arbitrarily close endpoints.

For $G$ use $\xi=b$ and retain only $D>2b$. For $B$ use $\xi=\min(a,D/2)$, which can only increase the count. For the labelled counts, the factors multiplying the integrals in units of $\M$ are bounded below for $G$ and above for $B$ by
\[
 g_*(D)=\frac{2}{D}\log(D/b-1),\qquad
 b_*(D)=\frac{2}{D}\left(1+\frac{(D/a-3)_+^2}{4}\right),
\]
respectively, up to $O(\eta)+o(1)$. Indeed $D/b<4$ and the correction integral in $sF(s)/(2\e^\gamma)$ is bounded above by $\int_3^s(v-3)\,dv/2$ for $3<s<4$. Set $g_*(D)=0$ for discarded cells.

\section{The cells and their measures}
For the positive contribution take $n=j=2,3$ separate blocks of labelled primes. For the negative contribution $4\le j\le19$ use $n=4$ blocks, consisting of the first three primes separately and the product of all remaining primes. Denote the block exponents by $v_1,\ldots,v_n$.

\lead{Grid.} Use $R=16000$ for $G$, $R=2000$ for $B$. Each block is assigned to
$[k_i/R,(k_i+1)/R)$, with $k_i\ge aR$ for $G$ and $k_i\ge bR$ for $B$. In the limiting simplex the full-dimensional cells have
\[
 r=R/2-\sum_i k_i\in\{1,\ldots,n-1\}.
\]
For each nonempty proper subset of blocks let $l_0,l_1$ be the sums of its left and right endpoints. Round $l_0$ down and $l_1$ up to units of $10^{-6}$. Form both limits in (4), take the maximum over all choices, cap at $0.0975$ and round down to units of $10^{-6}$, using zero if negative. This determines $D$ and an assignment attaining the bound, with ties broken arbitrarily. The next bound gives $D\ge0.0536$ on every negative cell.

\lead{Sharp lower bound on the negative grid.} In fact every four indices $k_i\ge52$ of sum at most 1000 admit a level of at least $0.0536$. It suffices to select a proper group of size $j$ and index sum $s$ with $156\le s$ and $s+j\le449$. For $s\le215$ use the first orientation in (4), and for $s\ge216$ use the second. The endpoint roundings are exact. A singleton works if any index lies in $[156,448]$. Otherwise at most one index is at least 449. Among three remaining indices in $[52,155]$, take the first two if their sum reaches 156, or all three otherwise. Equality is attained at $(52,52,52,843)$.

For finite $X$ the exponent sum is strictly below $1/2$ by $O(1/L)$. The extra cells with $r=n$ can be discarded in $G$. In $B$ use their own assignments by the preceding bound. Each coordinate is within $O(1/L)$ of its upper endpoint, so the limiting section has zero volume. The upper sieve and (5)--(6) give a total $o(\M)$ for these cells. For large $X$ no further boundary case occurs.

\lead{The grouped negative density.} Write $b_0(v)=1/v$ for $v\ge b$, zero otherwise, and $B_i(v)=b_0^{*i}(v)/i!$ for additive convolution. Put
\[
 S_i(v)=vB_i(v),\qquad
 H_*(v)=\sum_{i=1}^{16}\frac{S_i(v)}{(i+1)(i+2)(i+3)} .
\]
Integrating the last $i=j-3$ coordinates of (6) at fixed sum $v_4$ gives the density
$H_*(v_4)/(v_1v_2v_3v_4)$, summed over $j$. Indeed $i!/(i+3)!$ is exactly the extra factor displayed above. The level and cell bounds are invariant under permutation of the four blocks. Thus after summing over the cells we may use
\[
 \frac{H_*(v_1)+H_*(v_2)+H_*(v_3)+H_*(v_4)}
 {4v_1v_2v_3v_4}
\]
as the density. This symmetrization is used only in the limiting integral.

\section{An integer certificate for the signs}
The section of a cell has volume $R^{1-n}V_{n,r}$ in the first $n-1$ coordinates. The values of $V_{n,r}$ in increasing order of $r$ are
\[
 (1),\qquad (1/2,1/2),\qquad (1/6,4/6,1/6)
\]
for $n=2,3,4$ respectively. These are the unit-cube slice densities at $r$, obtained by inclusion--exclusion on the coordinates exceeding one. Sort the indices and put $m_k=\prod_s (\#\{i:k_i=s\})!$. A sorted cell represents $n!/m_k$ labelled cells.

On the positive side use the right endpoints in the denominator in (6). On the negative side use left endpoints in the denominator and right endpoints for $H_*$. After inserting the section volumes and permutations, the lower summands for $n=2,3$ and upper summands for $n=4$ are, respectively,
\[
 \frac{R V_{n,r}g_*(D)}{m_k\prod_i(k_i+1)},\qquad
 \frac{6R V_{4,r}b_*(D)\sum_i H_*((k_i+1)/R)}{m_k\prod_i k_i}.
\]
The factor $6$ is $4!/4$. All endpoint bounds are in the required direction because $S_i$ is nondecreasing. Indeed $S_1=\one_{[b,\infty)}$ and by convolution symmetry
\[
 S_{i+1}(x)=\int_{ib}^{x-b} S_i(v)\,\frac{dv}{v}\qquad(x\ge(i+1)b),
\]
with zero below the support. To see this, multiply the convolution by $x$, write $x$ as the sum of the $i+1$ prime exponents and cancel one denominator in each of the equal integrals.

\lead{Reproduction.} From the source directory run \texttt{python3 anc/margin.py} with Python 3.8 or later and its standard library. The program \texttt{check.py} bounds the recurrence from above on a mesh of $10^{-5}$, using the right endpoint for the numerator and the left for the denominator. It rounds up at each step in units of $10^{-12}$. For $g_*$ it bounds $\log(D/b-1)$ below by 18 positive terms of $2\operatorname{arctanh}((D-2b)/D)$, rounding down throughout. It rounds $b_*$ up to units of $10^{-6}$. Each final cell contribution is rounded outward to units of $10^{-12}$.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Contribution & Sorted cells & Bound before window factor\\
\midrule
$G$, two primes & 3,552 & $\ge 50.800688775121$\\
$G$, three primes & 7,387,051 & $\ge 115.822454294662$\\
$B$, four or more primes & 10,467,798 & $\le 156.163723676229$\\
\bottomrule
\end{tabular}
\end{center}
The second program, \texttt{labeled.py}, enumerates all 292,706,380 labelled cells and obtains the same bounds. Both programs use arbitrary-precision integer arithmetic. As a separate check, for minimum allowed index $k_0$ the ordered cell count is
\[
 \sum_{r=1}^{n-1}\binom{R/2-r-nk_0+n-1}{n-1}.
\]
It gives $7\,104$, $44\,302\,336$ and $248\,396\,940$ for $n=2,3,4$. These counts follow by subtracting $k_0$ from each index and counting weak compositions.

\section{Conclusion and relation to the Fourier problem}
\lead{Normalization.} Put
\[
 D_X^*=\mathfrak S(X)\frac{X}{L^4},\qquad
 K_*=\frac{10^{-10}C}{1/2-h_0}\log(h_1/h_0)>0
\]
with $C$ from Section 7. Then
\[
 1\le \liminf_{X\to\infty}\frac{t\M}{K_*D_X^*}
 \le \limsup_{X\to\infty}\frac{t\M}{K_*D_X^*}
 \le \frac{1.000001(1/2-h_0)}{1/2-h_1}<1.0002 .
\]
Indeed for $p$ in the bin with left endpoint $P$ the number of choices of $q,\ell$ in Section 1 is uniformly
\[
 (1+o(1))\,\frac{10^{-10}X}{tP L^2(1/2-\log P/L)}
\]
by the prime number theorem on fixed-ratio intervals. The coefficient is twice the product of the two window lengths. There are $O(1)$ exclusions for primes dividing $X$ and each interval contains a number of primes tending uniformly to infinity. Bound $p/P$ between 1 and $1.000001$, bound $\log P/L$ between $h_0,h_1$ and use the reciprocal prime sum in Section 1.

Combine Sections 7--9. First fix the auxiliary sieve parameter $\eta$, then let the target grow. All cells and values of $D$ form a fixed finite family. The total coefficient of $O(\eta)$ stays bounded because the total integral of the unsifted densities in (6) is bounded, the cutoffs are separated from zero and the dimension bound is uniform. Letting $\eta$ tend to zero gives
\[
 \begin{aligned}
 \liminf_{X\to\infty}\frac{\widetilde G}{\M}&\ge166.623143069783\log(0.714/0.70),\\
 \limsup_{X\to\infty}\frac{\widetilde B}{\M}&\le156.163723676229\log(0.7144/0.70).
 \end{aligned}
\]
For $P_n(x)=\sum_{j=1}^n(-1)^{j+1}x^j/j$ we have $P_4(x)\le\log(1+x)\le P_3(x)$ for $0<x<1$. The above two estimates yield
\[
 \begin{aligned}
 \liminf_{X\to\infty}\frac{\widetilde G-\widetilde B}{\M}
 &\ge 166.623143069783\,P_4(1/50)\\
 &\quad-156.163723676229\,P_3(18/875)>0.1196 .
 \end{aligned}
\]
The script \texttt{anc/margin.py} runs both enumerations, compares their outputs and checks the last inequality by rational arithmetic. The square loss in Section 2 is $o(\M)$. Each surviving triple and choice of $v$ determines a solution, and the disjoint prime ranges recover the triple. Every odd prime divisor of the product is at least $X^{h_0}>X^{1/42}$. Since $t\le2$, the normalization gives
\[
 \liminf_{X\to\infty}\frac{R_X}{K_*D_X^*}>0.0598 .
\]
This implies the stated bound with coefficient $0.015$. \hfill$\square$

\lead{The pointwise estimate obtained here.} For $(k,X)=1$, set $\ee{y}=\exp(2\pi\mathrm i y)$ and $c_k(j)=\sum_{r\bmod k,\,(r,k)=1}\ee{jr/k}$. On the units modulo $k$, the centered progression test in (1) is exactly
\[
 \one_{A\equiv X\bmod k}-\frac1{\vp(k)}
 =\frac1k\sum_{j=1}^{k-1}\ee{-jX/k}
   \left(\ee{jA/k}-\frac{c_k(j)}{\vp(k)}\right).
\]
For a nonunit $A$ multiply the right side by $\one_{(A,k)=1}$ and use the comparator in (1). This follows by subtracting the average of additive orthogonality over the unit group. Estimate (5) controls these centered frequencies after the signed averaging imposed by the sieve. The target stays fixed throughout.

\lead{Scope of the argument.} Requiring $u/t$ and $c$ both prime would remove the short variable in (1). We do not obtain the corresponding pointwise integral estimate for that stronger restriction. Sections 17--18 give one for the sums used here.
\section{A distribution estimate for the short prime}

We prove (1) under the hypotheses of Section 3. In Sections 11--16 write
$N=U=X^h$, $M=V$, so $h_0\le h\le h_1$ and $MN\asymp X$.
The letters $n,m$ now denote the short prime and the long variable.
The interval of primes can be any subinterval of $(N,2N]$, with the primes
dividing $X$ removed. The long coefficients can be arbitrary with modulus at most one.
All bounds are uniform in these choices. A product $nm\asymp X$ has bounded
multiplicity since it has $O(1)$ prime factors above $X^{h_0}$.
We write $\tau$ for the divisor function. For each fixed $j$ we use
$\sum_{u\le x}\tau(u)^j\ll_j x(1+\log x)^{2^j-1}$, which follows from
$\tau(u)^j\le \tau_{2^j}(u)$ and harmonic summation.

\lead{An additional exponent inequality.} Put $Q_1=X^A$, $Q_2=X^B$,
$Q_3=X^C$ and $\theta=7/32$. The last comparison needed for the
spectral estimate of Assing, Blomer and Li follows from (2). Indeed
\[
\begin{aligned}
 2h+A+4B+3C
 &=\tfrac78(2h+B+2C)+\tfrac58(\theta+h+A+5B+2C)\\
 &\qquad+\tfrac38(A-h)-\tfrac{35}{256}\\
 &<\tfrac78+\tfrac{10}8-\tfrac{35}{256}
 =2-\tfrac3{256}.
\end{aligned}
\]
This inequality also holds for the dyadic range containing $k_1=1$.

\lead{Removing large smooth parts.} Write $P^+(n)$ and $P^-(n)$ for the largest and smallest prime divisors of $n>1$, respectively, with $P^+(1)=1$ and $P^-(1)=\infty$. Let $z_0=X^{1/(\log L)^3}$
and write $d_i$ for the part of $k_i$ supported on primes at most
$z_0$, for $i=2,3$. Discard tuples with either $d_i>Y_0=X^{1/\log L}$.
Indeed the contribution of a single tuple is $\ll XL/(k_1k_2k_3)$
by bounded multiplicity, the usual totient bound and $k_1k_2k_3\ll X^{0.598}$.
With $\delta=1/\log z_0$ we have
\[
 \sum_{\substack{d>Y_0\\P^+(d)\le z_0}}\frac1d
 \le Y_0^{-\delta}\prod_{p\le z_0}(1-p^{-1+\delta})^{-1}
 \le \exp(-(\log L)^2)L^{O(1)}
\]
by Mertens' theorem, since $p^\delta\le \mathrm e$ in the product.
The remaining harmonic sums cost powers of $L$.

Group the moduli as $q=k_1d_2d_3$, $r=k_3/d_3$, $s=k_2/d_2$.
Split into dyadic ranges $q\sim Q$, $r\sim R$, $s\sim S$,
allowing $Q=1/2$ for $q=1$. Each of $k_2,k_3$ has a prime divisor
at least $X^{0.026}>z_0$, so $R,S\ge X^{0.026}/2$ in a nonempty block.
All prime factors of $rs$ exceed $z_0$. Put $W=RS$.
Since $Q\ll Q_1Y_0^2$, $R\ll Q_3$, $S\ll Q_2$, and $qrs=k_1k_2k_3$,
the preceding inequality and (2) imply
\begin{equation}
\begin{aligned}
 Q&\le NX^{-\kappa},& QW&\ll X^{0.598},\\
 N^2 R^2 S&\le X^{1-\kappa},&
 (X^\theta+NR/S)NQR^2S^5&\le X^{2-\kappa}.
\end{aligned}
\end{equation}
Here one may take any fixed $0<\kappa<\min(\eps,3/256)/2$.
The second monomial in the last bound is $N^2QR^3S^4$.

The coefficient $a(q,r,s)$ of the ordered triple is the sum of
$\gamma_1(q/(d_2d_3))\gamma_2(d_2s)\gamma_3(d_3r)$ over $d_2d_3\mid q$
with the stated smoothness, support and size conditions. It is supported
on $(qrs,X)=1$ and bounded in modulus by $\tau(q)^2$. For fixed $d_2,d_3$
the three weights separate. We keep the coefficient intact until Section 14.

\section{Dispersion at the fixed residue}

Let $\psi(t)=\exp(-\pi t^2)$. Cauchy--Schwarz in $q,m$ bounds the
squared error of a block by $O(QM)\mathcal D_0$, where
\[
 \mathcal D_0=\sum_{q\sim Q}\sum_{m\in\Z}\psi(m/M)
 \left|\sum_{\substack{r\sim R,\ s\sim S,\ n\sim N\\ (n,qrs)=1}}
 a(q,r,s)\alpha_n
 \left(\one_{mn\equiv X\bmod qrs}
       -\frac{\one_{(m,qrs)=1}}{\vp(qrs)}\right)\right|^2 .
\]
Indeed $\psi$ is bounded below on $[1,2]$. A nonunit $n$ contributes
nothing because $(X,qrs)=1$. It suffices to show
$\mathcal D_0\ll_D MN^2/(QL^D)$ for every fixed $D>0$.
In the expanded square write $w_i=r_i s_i$, $k_i'=qw_i$,
$g=(k_1',k_2')$, $K=[k_1',k_2']$, where brackets denote the least
common multiple. Each $w_i$ has at most $\tau(w_i)$ decompositions.

\lead{Terms with a comparator.} At fixed indices, before multiplication
by the coefficients, the two mixed terms and the double comparator together give
\[
 -\frac{M}{K\vp(g)}+
 O\left(\frac{L^2\tau(k_1')\tau(k_2')}{QW}\right).
\]
Indeed, the Gaussian mass in a progression modulo $d$ is $M/d+O(1)$
by bounded variation. In a unit class modulo $k_1'$ impose $(m,k_2')=1$
by inclusion--exclusion. The resulting density divided by $\vp(k_2')$ is
\[
 \frac{1}{k_1'\vp(k_2')}
 \prod_{\substack{p\mid k_2'\\p\nmid k_1'}}(1-1/p)
 =\frac{1}{K\vp(g)}.
\]
The same density occurs in reverse order and for the double comparator,
since $\vp(k_1')\vp(k_2')=\vp(K)\vp(g)$. The errors sum to
$\ll N^2 W L^{O(1)}$ by the divisor moment bounds. This is negligible
since $QW\ll X^{0.598}$ and $M\gg X^{0.975}$.

\lead{Exceptional pairs.} In the comparator main term and the double
congruence we remove the union of
\[
 n_1=n_2,\qquad (w_1,w_2)>1,\qquad (q,w_2)>1.
\]
For the comparator use $1/(K\vp(g))\ll L/(QW)^2$. The diagonal
saves $1/N$ by counting. Each shared prime in the other two cases
exceeds $z_0$. The unweighted fraction of pairs of integers in the
corresponding ranges sharing such a prime is $\ll\sum_{j>z_0}j^{-2}$.
Indeed a range of scale $T'$ contains $O(T'/j)$ multiples of $j$,
including when $j>2T'$ and there are none. Apply Cauchy--Schwarz and
the divisor moment bounds to absorb the weights and decompositions.
The resulting saving of a fixed power of $z_0$ dominates every power of $L$.

\lead{A divisor truncation for the double congruence.} Restrict
$|m|\le ML$ with negligible Gaussian tail. The case $m=0$ gives
no hit. Write $B_i=|mn_i-X|>0$ since $n_i\nmid X$. Terms with
$\max_i\tau(B_i)>L^J$ are negligible for $J$ large in terms of $D$.
By symmetry we can bound the tail with the larger count assigned to
index 1. Given $m,n_1$, the choices for $q,r_1,s_1$ and their weights
cost $\tau(B_1)^{O(1)}$ since $qw_1\mid B_1$.
The congruences force $n_2\equiv n_1\bmod q$, allowing $O(N/Q)$ choices.
For each one, $w_2\mid B_2$ gives at most $\tau(B_1)^{O(1)}$
weighted choices. Thus the tail costs
\[
 \ll (N/Q)L^{-J}\sum_{m,n_1}\tau(B_1)^{C_1}
 \ll (MN^2/Q)L^{C_2-J}
\]
for fixed $C_1,C_2$. For the last step group by $mn_1\ne0$ and
apply Cauchy--Schwarz to the divisor moments at $|mn_1|,|mn_1-X|\ll XL$.

\section{Exceptional pairs and the zero frequency}

On the truncated set fix $q,r_1,s_1,n_1$. The first congruence
allows $O(ML/(qw_1))$ values of $m$ by (7). On the diagonal the
remaining choices and all weights cost only $L^{O(J)}$, for a total
$\ll MN L^{O(J+1)}$. This suffices since $Q/N\le X^{-\kappa}$.
If a prime $p\mid(w_1,w_2)$ and $n_1\ne n_2$, then $qp\mid n_1-n_2$
even when $p\mid q$, because $qp$ divides both $qw_i$ and $m$ is
a unit there. This allows $O(\tau(w_1)N/(Qz_0))$ choices for $n_2$,
using that the difference is nonzero. The other choices cost $L^{O(J)}$.
If $(q,w_2)>1$, fix the second index first, count $O(N/Q)$ choices
for $n_1$ and use the shared-prime estimate of Section 12 for $q,w_2$.
These two errors are negligible. The truncations served only to
bound the omitted pairs. We retain all other terms with their original
Gaussian weights, allowing $(q,w_1)>1$.

\lead{The zero frequency.} Now $g=q$ and $K=q w_1w_2$. The double
congruence has one class modulo $K$ exactly when $n_1\equiv n_2\bmod q$.
Poisson summation together with the comparator yields the zero term
\[
 \frac{M}{q w_1w_2}\left(\one_{n_1\equiv n_2\bmod q}-\frac1{\vp(q)}\right).
\]
Within this term restore the diagonal at cost $\ll MN L^{O(1)}$.
Removing $(n_i,w_i)=1$ costs no more, since only $O(1)$ primes
per $w_i$ are excluded and $2Q<N$. For an excluded prime in one index, summing absolute values of the bracket over the other index costs $O(N/q+N/\vp(q))$. Summing the remaining weights by the divisor moment bounds gives $O(MN L^{O(1)})$. The prime sum now gives the
nonnegative variance
\[
 V_q=\frac1{\vp(q)}\sum_{\substack{\chi\bmod q\\\chi\ne\chi_0}}
           \left|\sum_n \alpha_n\chi(n)\right|^2.
\]
Take absolute values of the remaining weights and sum $1/(w_1w_2)$
over the four dyadic factor ranges. It remains to prove
$\sum_{q\sim Q}\tau(q)^4 V_q\ll_D N^2/L^D$.

The trivial bound $V_q\ll N^2/Q$ follows by counting prime candidates
in a given class. Remove $\tau(q)>L^J$ by the divisor moment bounds,
increasing $J$ as needed. For the rest group primitive conductors in
$[T',2T')$. Inducing a character loses no prime since $n>q$.
A conductor $d$ has reciprocal totient weight
$\sum_{q\sim Q,d\mid q}1/\vp(q)\ll L/d$, by $1/\vp(q)\ll L/q$.
Write $\mathcal S(\beta)=\sum_n\alpha_n\ee{n\beta}$. Gauss sums for primitive characters and orthogonality over all characters give
\[
 \frac{d}{\vp(d)}\sum_{\chi\bmod d}^{*}
       \left|\sum_n\alpha_n\chi(n)\right|^2
 \le \sum_{\substack{a\bmod d\\(a,d)=1}}|\mathcal S(a/d)|^2.
\]
Indeed, for primitive $\chi$ the sum of $\overline{\chi}(a) \mathcal S(a/d)$ over the unit classes equals the character sum times a Gauss sum of modulus $\sqrt d$. Extend the resulting nonnegative sum of squares to all characters. The reduced fractions for $d<2T'$ have spacing at least $(4T'^2)^{-1}$ on the circle. By Montgomery and Vaughan \cite[Theorem 1, (1.4)]{MV} the sum of the right sides for these $d$ is $\ll(N+T'^2)N$. The contribution of the conductor range is therefore
\[
 \ll L^{4J+1}(N+T'^2)N/T'.
\]
This suffices after summing $O(L)$ ranges with $L^{C_3}\le T'\le2Q$ for $C_3$ sufficiently large, since $Q/N$ saves a fixed power.

For smaller conductors use Siegel--Walfisz \cite[Corollary 5.29]{IK}. For any fixed $A,B>0$ and $d\le(\log x)^B$ the number of primes up to $x$ in each reduced class is $\operatorname{li}(x)/\vp(d)+O_{A,B}(x/(\log x)^A)$. This form follows by removing prime powers and partial summation. Subtract at the two endpoints and sum against a nonprincipal primitive character. Since $\log N\asymp L$, choosing $A$ large absorbs the loss from the residue classes, the number of small conductors and their characters. Removing the primes dividing $X$ costs only $O(1)$ per sum. This proves the zero-frequency estimate.

\section{Keeping the full reciprocal phase}

Let $\mathcal E$ denote the remaining nonzero Poisson sum divided by $M$.
We seek a power saving over $N^2/Q$. Since $\wt\psi=\psi$ and
$K\asymp QW^2$, we can restrict to
$0<|h|\le H_0=QW^2L^2/M$ with a negligible error. Here $h$ denotes an
integer frequency. If $H_0<1$ the sum is empty. Otherwise write
$f=(n_1-n_2)/q\ne0$. The Chinese remainder theorem and reciprocity give
\[
 \mathrm e\!\left(Xh\left(\frac{\overline{n_1 w_2}}{qw_1}
             +\frac{\overline{n_2 qw_1}}{w_2}\right)\right)
 =
 \mathrm e\!\left(\frac{Xhf\overline{n_2 w_1}}{n_1w_2}\right)
 \mathrm e\!\left(\frac{Xh}{n_1 K}\right).
\]
Bars denote inverses modulo the displayed denominators. The inverses
exist since $(qw_1,w_2)=1$, $(n_i,qw_i)=1$ and the primes are distinct.
Indeed replace $\overline{n_1w_2}/(qw_1)$ modulo one by
$-\overline{qw_1}/(n_1w_2)+1/(n_1K)$. For the second term choose the inverse of $n_2qw_1$ modulo $n_1w_2$. This is possible since $(n_2qw_1,n_1)=(n_2qw_1,w_2)=1$, even if $n_1\mid w_2$. Combining the two inverse terms
over $n_1w_2$ gives the numerator $(n_1-n_2)\overline{n_2 q w_1}$.
Cancel $q$, which is invertible there.

\lead{Separating the smooth variables.} Fix the four smooth parts
of the two coefficients, at a total cost $Y_0^4=X^{o(1)}$. Use
$q=(n_1-n_2)/f$. With $f,n_1,n_2,r_1,r_2,s_2$ fixed, expand the factor
\[
 \psi(hM/K)\,\mathrm e\!\left(\frac{Xh}{n_1 K}\right)
\]
in a Fourier series in $h/H_0,s_1/S$. On $[-1,1]\times[1,2]$ both
arguments are multiples of the ratio of the coordinates with multipliers
$O(L^2)$ since $MN\asymp X$. Multiply by a fixed smooth cutoff equal
to one there, supported in a larger rectangle away from $s_1/S=0$,
and extend periodically. Two integrations by parts in each active
coordinate give the summable majorant
$L^{O(1)}(1+|j|)^{-2}(1+|k|)^{-2}$ for the Fourier coefficients.
The bound is uniform over the outer indices. The inner twists at a
fixed pair of Fourier indices are independent of those outer indices.

\lead{Cauchy--Schwarz.} Absorb $S/s_1$ from the factor $1/K$ into the
coefficient of $s_1$. Its only remaining dependence on the outer
variables is the restriction $(s_1,Xn_1r_2s_2)=1$.
In particular there is no restriction $(s_1,q)=1$. To see the separation explicitly, let $\delta$ be the fixed smooth part of $k_2$ in the first coefficient. The inner coefficient at this mode is the product of
\[
 \frac S{s_1}\gamma_2(\delta s_1)
 \one_{P^-(s_1)>z_0}
\]
and a unit Fourier twist in $s_1/S$. The factor at $h$ is a unit twist in $h/H_0$. The mode coefficients depending on the outer variables are bounded by the preceding summable majorant. The condition $\delta\mid q$ is an outer test. Apply
Cauchy--Schwarz for each Fourier mode over $f,n_1,n_2,r_1,r_2,s_2$.
There are $\ll X^{o(1)}N^2R^2S$ choices since $q\mid n_1-n_2\ne0$.
Set $b'=n_2r_1$, $c'=n_1r_2s_2$. The number of decompositions of
$b',c'$ is at most $\tau(b')\tau(c')^2=X^{o(1)}$ and $f$ then fixes $q$.
In particular $(b',c')=1$ since $(r_1,w_2)=(n_2,w_2)=(r_1,n_1)=1$
and the primes are distinct.

Choose the least prime $p_*\nmid X$. The Chebyshev bound
$\sum_{p\le t}\log p\gg t$ implies $p_*\ll L$, so $p_*<z_0$.
All prime factors of $r_i,s_i,n_i$ exceed $p_*$. Thus we can retain
$(b',p_*c')=(s_1,p_*Xc')=1$ in enlarging the positive second moment.
Put
\[
 B'=NR,\quad C'=NRS,\quad F_0=2N/Q,\quad Z=S^2,\quad Y=4F_0H_0S.
\]
Use a nonnegative smooth majorant $G\ge1$ on the product ranges,
supported on $b'\asymp B'$, $c'\asymp C'$ with the derivative of
order $(i,j)$ bounded by $O_{i,j}(B'^{-i}C'^{-j})$.
After the enlargement and summing the Fourier majorant we obtain
\[
 |\mathcal E|\ll X^{o(1)}
       \frac{N R S^{1/2}}{Q R^2 S^2}\,\mathcal W^{1/2}
   =X^{o(1)}\frac{N^2}{Q}(\mathcal W/P_0)^{1/2},
 \qquad P_0=N^2R^2S^3,
\]
up to the negligible tail. Here $\mathcal W$ is the maximum over
$|\lambda_s|,|\rho_h|\le1$ of
\[
 \sum_{\substack{b',c'\\(b',p_*c')=1}}G(b',c')
 \sum_{0<|f|\le F_0}
 \left|\sum_{\substack{s\sim S\\(s,p_* Xc')=1}}
 \sum_{0<|h|\le H_0}\lambda_s\rho_h\,
 \mathrm e\!\left(\frac{Xhf\overline{b's}}{c'}\right)\right|^2 .
\]
The coefficients are common to all $b',c',f$. Absorb $(s,p_*X)=1$
into $\lambda_s$.

\section{The diagonal and the restricted coefficient norm}

Write $T_0=(H_0 S)^2 F_0$. By (7) we have
\[
 \frac{F_0 H_0}{S}\asymp\frac{N^2R^2S}{X}L^2\ll X^{-\kappa} L^2,
 \qquad H_0\ll S,\qquad Y\ll Z,\qquad XY\ll L^2 C'B'Z.
\]
Expand the square for fixed $\lambda,\rho$ and set $k=hs'-h's$.
For $k=0$, fix $h,s'$ and factor their nonzero product as $h's$.
This gives $X^{o(1)}$ choices, so the diagonal contribution
divided by $P_0$ is
\[
 \ll X^{o(1)}B'C'F_0H_0 S/P_0
 = X^{o(1)}F_0H_0/S \ll X^{-\kappa+o(1)}.
\]

\lead{Off-diagonal.} For $k\ne0$ let $y=|fk|\le Y$ and $z=ss'\asymp Z$.
Treat the two signs of $fk$ separately, conjugating the entire negative-sign sum, including its coefficients, when bounding its modulus.
The phase becomes $\ee{Xy\overline{b'z}/c'}$.
The remaining coprimalities give $(b'z,p_*c')=1$ and $(z,p_* X)=1$.
In particular the combined weight $b_{z,y}$, formed by summing
$\lambda_s\overline{\lambda_{s'}}\rho_h\overline{\rho_{h'}}$ over the
allowed indices for this sign, is independent of $b',c'$.

For each integer $d\ge1$,
\begin{equation}
 \sum_{z,y:\, d\mid y}|b_{z,y}|^2\ll X^{o(1)}T_0/d .
\end{equation}
Indeed $d>Y$ contributes nothing. Given $z,y$ and a sign, at most
$X^{o(1)}$ quadruples $(s,s',f,k)$ are possible by factorization.
For fixed nonzero $k$, write $J_{s,s'}(k)$ for the number of solutions
in $h,h'$. For $J_{s,s'}(k)>0$ we have $g=(s,s')\mid k$ and
$J_{s,s'}(k)\ll1+H_0g/S$ by spacing. For each such $g$,
$\sum_{(s,s')=g}J_{s,s'}(k)\ll X^{o(1)}H_0S/g$ by factoring the
nonzero integers $h(s'/g)$ and $h(s'/g)-k/g=h'(s/g)$. The first
integer has absolute value at most $2H_0 S/g$, and each factorization
has $X^{o(1)}$ choices. Consequently
$\sum_{s,s'}J_{s,s'}(k)^2\ll X^{o(1)}H_0 S$ since $H_0\ll S$.
Apply Cauchy--Schwarz over the quadruples. For fixed $f$ at most
$O(H_0S(f,d)/d)$ nonzero $k$ satisfy $d\mid fk$. Summing in $f$ and using
$\sum_{0<|f|\le F_0}(f,d)\ll F_0\tau(d)$ gives (8).

\section{Application of the spectral theorem}

Apply Assing, Blomer and Li \cite[Theorem~2.3, pp.~4--5 of the arXiv version]{ABL}, abbreviated ABL below.
Take $q=c_0=d_0=1$, $a=X$ and use the
following parameters, with names in the first row local to ABL.
\[
\begin{array}{c|ccccc}
 \text{variable}&c&d&n&r&s\\\hline
 \text{value}&c'&b'&p_* y&z&p_*\\
 \text{scale or bound}&\asymp C'&\asymp B'&p_*Y&\asymp Z&p_*/2
\end{array}
\]
The scales are at least one, including $p_*/2$ when $p_*=2$. Use a smooth partition of unity on the support of $G$ in $b',c'$ with a bounded number of overlapping open dyadic intervals. Split the discrete $z$-support $(Z,4Z]$ into two dyadic ranges. Use fixed scaled smooth cutoffs in the last two variables $r,s$ equal to one on the coefficient supports. In $n$ use the product of a smooth cutoff rising from zero to one on $[1/2,1]$ and one falling from one to zero on $[p_*Y,2p_*Y]$. Every derivative of order $j$ in a coordinate $u$ costs $O_j(u^{-j})$, with the corresponding product bound for mixed derivatives. These bounds imply the smoothness hypothesis of ABL.

The condition $(qrd,sc)=1$ becomes $(b'z,p_*c')=1$. The inverse modulo $p_*c'$ reduces to the inverse modulo $c'$, and the factor $p_*$ in $n$ cancels the same factor in $sc$. The support also satisfies $(a,rs)=(X,zp_*)=1$ as used in \cite[Lemma~3.4]{ABL}. This is why we choose the auxiliary prime to avoid the target.

Set the spectral coefficient at $(p_* y,z,p_*)$ equal to $b_{z,y}$
and zero elsewhere. For $d\mid X^\infty$, $d\mid p_*y$ is equivalent
to $d\mid y$. Thus the squared norm of the restricted coefficient
$\widetilde b(d)$ in ABL is at most $X^{o(1)} T_0/d$ by (8).

\lead{Bounding the exceptional spectrum.} Write $\mathcal W_1$ for the off-diagonal. In ABL the
Ramanujan--Petersson exponent can be taken to be $7/64$ by \cite[Section~2, p.~3]{ABL}, so twice that
exponent is at most $\theta=7/32$. For every fixed $\eta>0$, ABL
and (8) give
\[
\begin{aligned}
 |\mathcal W_1|^2\ll_{\eta} X^{\eta+o(1)} T_0
 \bigg(&X^\theta\!\sum_{\substack{d\mid X^\infty\\d\le 2p_*Y}}
 d^{\theta-1}\big[C'(Z+Y/d)(C'+B'Z)+XYZ\big]\\
 &+ C'^2B'\sqrt{Z(Z+Y)}+B'^2YZ\bigg).
\end{aligned}\tag{8a}
\]
The factors $p_*^{O(1)}$ have been absorbed into $X^{o(1)}$.
All ABL scales are polynomially bounded, so its two arbitrarily
small exponents can be chosen to incur at most $X^\eta$ after squaring.
The sum of $d^{\theta-1}$ is at most
$\prod_{p\mid X}(1-p^{\theta-1})^{-1}=X^{o(1)}$ because the logarithm
of this product is $O(\sum_{j\le O(L)}j^{\theta-1})=o(L)$.

\lead{Normalization.} We have $B'Z\ge C'$, $Y\ll Z$ and
$XY\ll L^2 C'B'Z$. The term $B'^2 YZ$ is $O(C'B'Z^2)$.
The term $C'^2 B'\sqrt{Z(Z+Y)}$ in (8a) is $O(C'^2 B' Z)$,
which divided by $C'B'Z^2$ is $O(C'/Z)=O(NR/S)$.
Thus
\[
\begin{aligned}
 \frac{|\mathcal W_1|^2}{P_0^2}
 &\ll_\eta X^{\eta+o(1)}\frac{T_0 C'B' Z^2}{P_0^2}
       \left(X^\theta+\frac{NR}{S}\right)\\
 &\ll_\eta X^{\eta+o(1)}\frac{N Q R^2 S^5}{X^2}
       \left(X^\theta+\frac{NR}{S}\right)
 \ll_\eta X^{\eta-\kappa+o(1)} .
\end{aligned}
\]
Indeed $T_0=2QNR^4S^6L^4/M^2$ and $C'B'Z^2=N^2R^2S^5$.
Take $\eta=\kappa/4$. Combining with the diagonal gives
$\mathcal W\ll P_0 X^{-\kappa/4}$ for sufficiently large $X$.
The nonzero frequency sum divided by $M$ is consequently
$\ll (N^2/Q)X^{-\kappa/8+o(1)}$. Together with Sections 12--13 this gives
$\mathcal D_0\ll_D MN^2/(QL^D)$ for each fixed $D>0$. Thus the
block error in (1) is $\ll_D MN L^{-D/2}$. The dyadic subdivisions
in Section 11 cost only $O(L^3)$ and the discarded smooth parts save
every power of $L$. Taking $D$ sufficiently large proves (1).
\hfill$\square$

\section{A pointwise minor-arc bound for the new sums}
Here we deduce an integral estimate, including the choice of arcs. Fix one sieve remainder as in Section 5 and collect its weights by modulus,
\[
 a_k=\sum_{\substack{md=k\\d\mid P(z)}}w_m\lambda(d),\qquad
 P_X(\alpha)=\sum_{(p,q,\ell)\in\mathcal T}\ee{A\alpha},\qquad
 D_X(\alpha)=\sum_k a_k\sum_{1\le j\le X/k}\ee{kj\alpha}.
\]
We have $k\le X^{0.598}$, $(k,2X)=1$ on the support and $|a_k|\le\tau(k)$. For any fixed $R_0>0$, take $P=L^{C_0}$ with $C_0$ sufficiently large in terms of $R_0$. On the circle let $\mathfrak m$ be the complement of the disjoint arcs $|\alpha-b/r|\le P/X$ for $r\le P$, $(b,r)=1$. Then for every sufficiently large $X$,
\begin{equation}
 \left|\int_{\mathfrak m}P_X(\alpha)D_X(\alpha)\ee{-X\alpha}\,d\alpha\right|
 \ll_{R_0} X L^{-R_0}.
\end{equation}
This also holds for any of the fixed finite signed combinations in the proof. In particular taking $R_0>4$ gives an error $o(\M)$ for the new sums.

\lead{Full circle.} The coefficient is exactly $\sum_k a_k\sum_{\mathcal T}\one_{k\mid X-A}$. By (5) and the comparator estimates of Section 6 it equals
\[
 H\sum_k a_k/\vp(k)+O_{R_0}(XL^{-R_0}).
\]
It remains to recover this same expression on the major arcs.

\lead{Progressions near a rational.} Write $\alpha=b/r+\beta$ and $V(\beta)=\int_0^X\ee{\beta u}\,du$. If $r\mid k$, replacing the sum on $j$ by its integral costs $O(1+P)$ by the derivative bound. Otherwise geometric summation and partial summation give $O(r(1+P))$. Hence
\[
 D_X(b/r+\beta)=V(\beta)\sum_{r\mid k}a_k/k+O(X^{0.598}L^{O(1)}).
\]
The error is negligible after integration since the arcs have total length $O(P^3/X)$ and $|P_X|\le H$. We need only the rationals with $r$ dividing some supported $k$. Such $r$ are coprime to $2X$, and every prime in every triple exceeds $P$. In particular $tpq$ is a unit modulo $r$ for each triple.

\section{Matching the major arcs to the signed count}
For each relevant $r,b$ and $|\beta|\le P/X$, we have for arbitrarily large fixed $D_0$
\[
 P_X(b/r+\beta)=\frac{\mu(r)}{\vp(r)}P_X(\beta)+O_{D_0,C_0}(XL^{-D_0}).
\]
Indeed, hold $p,q$ fixed and apply Siegel--Walfisz \cite[Corollary 5.29]{IK} to the $\ell$ sum in each reduced class. The variation of $\ee{\beta tpq\ell}$ costs $O(1+P)$, and the average of $\ee{btpq\ell/r}$ over these classes is $\mu(r)/\vp(r)$. Removing $\ell\mid X$ costs $O(1)$ terms per pair. There are $O(T)$ possible pairs by unique factorization of $pq$. Taking $D_0$ large absorbs all powers of $P$ and $L$ in the integrated error.

The sum over reduced numerators of $\ee{-bX/r}$ is $\mu(r)$ since $(r,X)=1$. The common real integral is
\[
 \int_{-P/X}^{P/X}P_X(\beta)V(\beta)\ee{-X\beta}\,d\beta
     =H+O(H/P).
\]
For each triple this is the truncated Fourier inversion of the interval $[0,X]$ at $X-A$. The point is a fixed positive fraction of $X$ away from both endpoints. Equivalently, the integral for that triple is the sum of the sine integrals with arguments $2\pi P A/X$ and $2\pi P(X-A)/X$, divided by $\pi$. Integration by parts in each tail gives the uniform error.

The major contribution is therefore, up to the required error,
\[
 H\sum_k\frac{a_k}{k}\sum_{\substack{r\mid k\\r\le P}}\frac{\mu(r)^2}{\vp(r)}.
\]
Indeed the cost of $H/P$ here is $\ll H L^{O(1)}/P$ by the absolute divisor bounds. Extending the inner sum to all $r\mid k$ costs at most
\[
 H\sum_{P<r\le X}\frac{\tau(r)}{r\vp(r)}\sum_{j\le X/r}\frac{\tau(j)}j
 \ll H L^{O(1)}P^{-1/2}.
\]
Indeed $1/\vp(r)\ll\log(2r)/r$ implies
\[
 \sum_{r>P}\frac{\tau(r)}{r\vp(r)}
 \ll P^{-1/2}\sum_{r\ge1}\frac{\tau(r)\log(2r)}{r^{3/2}}
 \ll P^{-1/2}.
\]

The full divisor sum is $\prod_{p\mid k}(1+1/(p-1))=k/\vp(k)$. This proves (9) by subtraction. The argument estimates a signed integral at a single target. It makes no claim of a supremum bound for either polynomial on $\mathfrak m$. \hfill$\square$

\lead{Scope.} The additional prime in $u$, the divisibility weights on the complementary product, and the logarithmic major arcs are part of (9). Applying (9) to a polynomial with two prime variables or to a different choice of arcs would require a further argument.

\medskip
\begingroup\small
\lead{Provenance.} Jacob H. Johnson selected the three-prime-factor target and directed the investigation. OpenAI ChatGPT and Codex developed the proposed proof, drafted and revised the manuscript, searched for references, wrote the verification programs and performed automated checks and critical reviews. The numerical certificates check the finite bounds in Sections 9 and 10. The analytic proof has not been formally verified or peer reviewed.
\endgroup
\begingroup
\small
\clearpage
\pdfbookmark[1]{References}{refs}

\endgroup
\end{document}